\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hidelinks,pdftitle={Counterexamples to a conjecture of Berman and Paul on verifiable gossiping},pdfauthor={Morgan Shelton Carr}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{example}{Example}
\newcommand{\ghat}{\hat\gamma}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\lt}[1]{\texttt{#1}}
\newcommand{\inlean}[1]{\textup{[Lean: \texttt{#1}]}}
\title{\vspace{-4.4em}\Large\bfseries Counterexamples to a conjecture of Berman and Paul\\ on verifiable gossiping\vspace{-0.4em}}
\author{Morgan Shelton Carr\\ \normalsize Morgan Labs\\ \normalsize\texttt{morgan@morganlabs.org}}
\date{\normalsize January 3, 2027}
\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}\noindent
Berman and Paul (2002) conjectured that the minimum size of a $k$-verifiable gossip scheme on $n$ vertices, and also of a strongly $k$-verifiable one, is $\ceil{(k+4)n/2}-4$. We give explicit schemes on 11 and 14 vertices that beat this value. We then prove that both halves of the conjecture fail for every $n\ge 14$ and every $k\ge 1$, and that the gap grows without limit, at least like $\frac12\log_2 n$. The main results are proved in Lean~4.
\end{abstract}

\noindent\textbf{Credit and status.} The notion of $k$-verifiable gossiping, the bounds \eqref{eq:g} and \eqref{eq:gh} and the conjecture are due to Berman and Paul \cite{BP}. The construction starts from classical schemes with $2n-4$ calls by Baker and Shostak \cite{BS} and by Hajnal, Milner and Szemer\'edi \cite{HMS} (Section~\ref{se:proof}). AI systems found the examples and the proofs and wrote this text, the programs and the Lean files (Section~\ref{se:method}). No human expert has reviewed it. No earlier result found, checked January 3, 2027 (Section~\ref{se:known}). That does not prove that there is none.

\section{The conjecture}

We use the model of \cite{BP}. A \emph{scheme} on $n$ people (vertices) is a list of calls (edges) in a fixed order. Each person starts with one fact. In a call, each of the two people learns everything the other knows. A \emph{trail} from $u$ to $v$ is increasing if its calls appear in the order of the list. It may pass through a vertex more than once. A gossip scheme is \emph{$k$-verifiable} if for all $u\ne v$ there are at least $k+1$ increasing $u$--$v$ trails, no two with the same last call. It is \emph{strongly} $k$-verifiable if there are also, for every $u$, $k$ closed increasing $u$--$u$ trails besides the trivial one, again with different last calls (as in Section~2 of \cite{BP}). The minimum sizes are $\gamma(n,k)$ and $\ghat(n,k)$, so $\gamma\le\ghat$. We take $n\ge4$ and $k\ge1$ throughout.\footnote{The paper gives no range. Some small cases have to be left out: for $n=3$ and $k=2$ the upper bounds below would be 5, but trying all lists of calls shows that 6 calls are needed (\texttt{anc/code/three\_people.py}).} Berman and Paul proved (Theorem 3.2 of \cite{BP})
\begin{align}
\ceil{(k+4)(n-1)/2}-\floor{\log_2 n}&\;\le\;\gamma(n,k)\;\le\;\ceil{(k+4)n/2}-4,\label{eq:g}\\
\ceil{(k+4)n/2}-\floor{\log_2 n}-2&\;\le\;\ghat(n,k)\;\le\;\ceil{(k+4)n/2}-4,\label{eq:gh}
\end{align}
and on p.~298 they conjectured that the upper bound is exact:\footnote{On p.~297 of \cite{BP}, near the end of the proof of Theorem 3.2, ``$2n-2+\beta(n,k)-\floor{\log_2 n}$'' should read ``$n-1+\beta(n,k)-\floor{\log_2 n}$'', and the same holds for $\hat\beta$ in the bracket after it. This does not affect the lower bounds as stated, which are proved in Lean (Section~\ref{se:lean}).}
\[
\gamma(n,k)=\ghat(n,k)=\ceil{(k+4)n/2}-4 .
\]
We write $f(n,k)=\ceil{(k+4)n/2}-4=2n-4+\ceil{kn/2}$.

\medskip\noindent\textbf{Counting receipts.} Say that $v$ \emph{receives} the fact of $u$ in a call $vw$ if $w$ knew that fact just before the call. This happens exactly when some increasing $u$--$v$ trail ends with that call. So a scheme is $k$-verifiable if and only if everybody receives every other fact in at least $k+1$ calls, and strongly $k$-verifiable if and only if everybody also receives their own fact in at least $k$ calls \inlean{hasTrails\_iff}. We use this form from here on.

\section{Two explicit counterexamples}

\begin{example}[11 people, 23 calls]\label{ex:11} Here $f(11,1)=24$. The people are A to K.
\begin{center}\ttfamily
BF GK HJ CH BE GI AD CI DE CE EJ EK\\ EF AE EG AI EH FH DI DJ AB CG BK
\end{center}
Remove any one of the 23 calls, and everybody still learns every fact. This can be checked in 23 short runs. It implies $1$-verifiability, and more: there are two increasing trails with different last calls \emph{neither of which repeats a vertex}. Indeed, take $u\ne v$ and an increasing $u$--$v$ trail. Cutting out its loops leaves an increasing trail that repeats no vertex. Let $e$ be its last call. Without $e$ the list still contains an increasing $u$--$v$ trail. Cut out its loops too. It ends in a call other than $e$. Hence $\gamma(11,1)\le23$ \inlean{eleven\_ok}, and forbidding repeated vertices would not save the conjecture at this point. By \eqref{eq:g}, $\gamma(11,1)\ge22$, so it is $22$ or $23$, and we leave open which. (An exhaustive search of our own found no scheme with 22 calls, but that program is not attached and we claim nothing from it.) The list does not touch the $\ghat$ half: person E never gets their own fact back.
\end{example}

\begin{example}[14 people, 30 calls]\label{ex:14} Here $f(14,1)=31$. The people are A to N.
\begin{center}\ttfamily
AB CD EF CE GH IJ GI KL MN KM AC GK AG CK GB\\ GE GI GM BD BF BH BJ BL BN AC DE FH IJ KL MN
\end{center}
The table lists what each person receives, call by call (``all'' means all 14 facts). In every row each other letter occurs at least twice, and the person's own letter at least once. So this scheme is strongly $1$-verifiable \inlean{fourteen\_ok}.
\begin{center}\small
\begin{tabular}{@{}cl@{\qquad}cl@{}}
\toprule
A & B, CDEF, GHIJKLMN, all & H & G, all, all\\
B & A, all, CD, EF, GH, IJ, KL, MN & I & J, GH, all, all\\
C & D, EF, AB, GHIJKLMN, all & J & I, all, all\\
D & C, all, all & K & L, MN, GHIJ, ABCDEF, all\\
E & F, CD, all, all & L & K, all, all\\
F & E, all, all & M & N, KL, all, all\\
G & H, IJ, KLMN, ABCDEF, AB, CDEF, GHIJ, KLMN & N & M, all, all\\
\bottomrule
\end{tabular}
\end{center}
After the 30 calls everybody knows everything. So the 7 calls \texttt{AB CD EF GH IJ KL MN} give each person one more copy of every fact, their own included, and adding them $k-1$ times gives a strongly $k$-verifiable scheme with $7k+23$ calls. Since $f(14,k)=7k+24$, \emph{both halves of the conjecture fail for $n=14$ and every $k\ge1$} \inlean{fourteen\_below}. By \eqref{eq:gh}, $\ghat(14,k)=7k+23$ exactly \inlean{gammaHat\_fourteen}.
\end{example}

\section{The general theorem}

Put $N(D)=4\cdot2^D-\min(4,D-1)\,2^{D-1}$. So $N(D)=8,14,24,40$ for $D=1,2,3,4$, and $N(D)=2^{D+1}$ for $D\ge5$.

\begin{theorem}\label{th:main}
Let $D\ge1$, $k\ge1$ and $n\ge N(D)$. Then $\gamma(n,k)\le\ghat(n,k)\le 2n-4+\ceil{(kn-D)/2}$. \inlean{written\_theorem}
\end{theorem}

\begin{corollary}\label{co:all}
For every $n\ge14$ and every $k\ge1$, both $\gamma(n,k)$ and $\ghat(n,k)$ are smaller than $\ceil{(k+4)n/2}-4$. \inlean{general\_below}
\end{corollary}
\begin{proof} Take $D=2$: $2n-4+\ceil{(kn-2)/2}=f(n,k)-1$. \end{proof}

\begin{corollary}\label{co:gap}
For $n\ge64$ and every $k\ge1$, both are at least $\floor{(\floor{\log_2 n}-1)/2}$ below $f(n,k)$ \inlean{saving\_log}. So for every $m$ there is an $N$ such that for all $n\ge N$ and all $k\ge1$ both are at least $m$ below it \inlean{saving\_unbounded}.
\end{corollary}
\begin{proof} Take $D=\floor{\log_2 n}-1\ge5$, so that $N(D)=2^{D+1}\le n$. The bound of Theorem~\ref{th:main} is at least $\floor{D/2}$ below $f(n,k)$. \end{proof}

By \eqref{eq:gh}, $\ghat(n,k)$ is never more than $\floor{\log_2 n}-2$ below $f(n,k)$. So for $\ghat$ the logarithm is the right order of growth. For fixed $k$ the same follows for $\gamma$ from \eqref{eq:g}.

\section{Proof of Theorem \ref{th:main}}\label{se:proof}

\textbf{What is classical.} That $2n-4$ calls are enough, and necessary, for ordinary gossip with $n\ge4$ people is from \cite{BS,HMS} and others. In the scheme of \cite{BS} one of four people first calls each of the other $n-4$, then the four inform each other in four calls, and then one of them calls each of the $n-4$ again. In \cite{HMS} a new person is added to a scheme by one call before it and one after it. Berman and Paul (p.~296 of \cite{BP}) get the upper bounds in \eqref{eq:g} and \eqref{eq:gh} from a scheme with $2n-4$ calls, followed by calls in which everybody takes part equally often, or all but one person. All three ideas are used below. What we add is the choice of some people, the \emph{givers}, who in the first $2n-4$ calls receive every other fact at least twice and their own fact at least once.

\textbf{The idea.} The usual scheme makes everybody fully informed in $2n-4$ calls and then adds about $kn/2$ calls. We save because the givers collect a second copy of every fact while they inform others. Each giver then needs one extra call fewer. Call a person \emph{full} when they know all $n$ facts.

\medskip\noindent\textbf{Definition.} A \emph{prepared} scheme for $(n,D)$ has $n\ge D+2$ people, $2n-4$ calls and a set of $D$ givers. Every non-giver receives every other fact at least once. Every giver receives every other fact at least twice, and their own fact at least once.

\begin{lemma}[extra calls]\label{le:extra}
From a prepared scheme for $(n,D)$ we get, for every $k\ge1$, a strongly $k$-verifiable scheme with $2n-4+\ceil{(kn-D)/2}$ calls. \inlean{Prepared.finish}
\end{lemma}
\begin{proof}
After the prepared scheme everybody is full, so each further call gives both people one more copy of every fact. It is enough to add calls so that each giver is in at least $k-1$ of them and everybody else in at least $k$. List the givers as $g_1,\dots,g_D$ and the others as $a_1,\dots,a_r$, where $r=n-D\ge2$. Write down the sequence $g_1,\dots,g_D,a_1,\dots,a_r$ a total of $k-1$ times, and then $a_1,\dots,a_r$ once. It has $kn-D$ entries. Neighbours in it are different people, because $a_r$ is followed only by $g_1$ or $a_1$. Now let the 1st entry call the 2nd, the 3rd the 4th, and so on. If one entry is left over, it is the final $a_r$, who calls $a_1$. These are $\ceil{(kn-D)/2}$ calls.
\end{proof}

\begin{lemma}[one more person]\label{le:add}
From a prepared scheme for $(n,D)$ we get one for $(n+1,D)$. \inlean{Prepared.addPerson}
\end{lemma}
\begin{proof}
This is the step of \cite{HMS}, with the same person $x$ in both calls, and with the receipts counted. Pick any old person $x$. The new person $q$ calls $x$ before all other calls, and $x$ calls $q$ after all of them. This adds 2 calls. The givers stay the same. Old facts reach the old people as before. After the first call $x$ holds $q$'s fact, and $q$ is silent until the end, so among the old people $q$'s fact travels with $x$'s fact. Hence an old person $v\ne x$ receives it at least as often as $x$'s fact. Person $x$ receives it in the first call, and then each time $x$'s own fact comes back, which is at least once if $x$ is a giver. Finally $q$, who is not a giver, receives all other facts in the last call, since $x$ is full by then.
\end{proof}

So it is enough to find a prepared scheme for $(N(D),D)$.

\begin{lemma}[givers and families]\label{le:scheme}
Suppose that a list of $n$ calls (the \emph{gather}) makes four \emph{core} people full, and that the other $n-4$ people are divided into families $E_1,\dots,E_D$ with different givers $z_1,\dots,z_D$ such that\\[2pt]
\hspace*{1em}\textup{(i)} $z_1$ is a core person, and for $j\ge2$ the giver $z_j$ belongs to one of $E_1,\dots,E_{j-1}$;\\
\hspace*{1em}\textup{(ii)} after the gather, each fact is known to somebody in $E_1$, and for $j\ge2$ each fact is known to somebody in $E_j$ or to $z_j$.\\[2pt]
Follow the gather by calls from $z_1$ to each member of $E_1$, then from $z_2$ to each member of $E_2$, and so on. The result is a prepared scheme for $(n,D)$. \inlean{scheme}
\end{lemma}
\begin{proof}
There are $n+(n-4)$ calls. By (i) and induction, each $z_j$ is full when their turn comes, so every person outside the core receives all facts, their own included, in the call from their family's giver. Also, whoever knows another person's fact after the gather has received it during the gather. So every core person receives every other fact at least once. This settles the non-givers. The giver $z_1$ receives every other fact during the gather, and by (ii) receives every fact, their own included, from the members of $E_1$. For $j\ge2$, the giver $z_j$ receives every fact, their own included, in the call that makes them full. Every other fact reaches $z_j$ a second time: during the gather if $z_j$ knew it after the gather, and otherwise from a member of $E_j$, by (ii). Lastly $n\ge D+3$, since $z_2,\dots,z_D$ are outside the core.
\end{proof}

\begin{lemma}[blocks]\label{le:blocks}
For every $D\ge1$ there is a prepared scheme for $(N(D),D)$.\\ \inlean{prepared\_8, prepared\_14, prepared\_24, prepared\_40, prepared\_big}
\end{lemma}
\begin{proof}
\emph{One block.} A block with a list of $m$ labels has $2^m$ people. At first each is the leader of a group of one. In round $t$ the groups are paired off, and the two leaders of each pair call each other. One of them leads the merged group. The other \emph{retires} with the $t$-th label of the list and makes no more calls in the gather. Both then know exactly the facts of the merged group. The groups after round $t$ partition the block, so:

(A) \emph{the people of a block who retired with one given label together know all facts of the block, and the last person to retire knows all of them alone.}

\smallskip\emph{The gather.} Take four blocks $B_1,\dots,B_4$ with the labels $1,2,\dots,D$ in this order, except that $B_i$ leaves out label $i$ whenever $i\le\min(4,D-1)$. Every block keeps $D$ as its last label. The number of people is $N(D)$. Let $x,x_1,y,y_1$ be the final leaders of $B_1,B_2,B_3,B_4$. After the blocks, make the calls $xx_1$, $yy_1$, $xy$, $x_1y_1$. Each gather call before $x_1y_1$ merges two groups, so there are $n-1$ of them, and $n$ with $x_1y_1$. Now $x$ and $y$ are full after $xy$. Before their last call $x_1$ knows $B_1\cup B_2$ and $y_1$ knows $B_3\cup B_4$, so these two are full as well. These four are the core.

\smallskip\emph{Families and givers.} Let $F_j$ be the set of people with label $j$. Take the families in the order $F_D,F_1,F_2,\dots,F_{D-1}$, with these givers.
\begin{itemize}\setlength{\itemsep}{1pt}
\item $F_D$: the giver is $y$. All four blocks have label $D$, so $F_D$ knows every fact by (A).
\item $F_j$ with $1\le j\le\min(4,D-1)$: the giver is the last person to retire in $B_j$. They have label $D$, so they are in the first family. By (A) $F_j$ knows the facts of the other three blocks, and the giver knows those of $B_j$.
\item $F_j$ with $5\le j\le D-1$: the giver is any member of $F_{j-1}$, the family just before. All four blocks have label $j$, so $F_j$ knows every fact by (A).
\end{itemize}
The givers are $y$, people with label $D$ in different blocks, and one person from each of $F_4,\dots,F_{D-2}$. So they are all different, and Lemma~\ref{le:scheme} applies.
\end{proof}

Lemmas \ref{le:blocks}, \ref{le:add} and \ref{le:extra}, in this order, prove Theorem~\ref{th:main}. \qed

\medskip
Example~\ref{ex:14} is the case $D=2$, $k=1$, with blocks AB, CDEF, GHIJ, KLMN and $x,x_1,y,y_1=$ A, C, G, K. Calls 1 to 14 are the gather, G and B are the givers, and the last six calls are extra calls, paired differently from Lemma~\ref{le:extra}.

\section{What is proved in Lean}\label{se:lean}

The folder \texttt{anc/lean} is a Lean~4 project \cite{Lean} that uses no other library. The definitions of \cite{BP}, with increasing trails, are in \texttt{Gossip/Defs.lean}. All names below are in the namespace \texttt{Gossip}. Some comments there refer to an earlier draft of this note, \texttt{full-proof-v3.md}. Its Part 1 is Section 2 here, and its Part 2 is Sections 3 and 4. The proofs contain no \texttt{sorry} and rest only on Lean's three standard axioms.

The Lean proof of Theorem~\ref{th:main} has the same lemmas as Section~4, with ``at most'' for the numbers of calls. The one difference is in Lemma~\ref{le:blocks}: for $D\le4$, Lean checks the four schemes as explicit lists, and it formalizes the general block argument for $D\ge5$. The lower bounds are those of \cite{BP}. Their Lean proof uses the idea of Lemma 3.1 there (p.~297), and a count of receipts replaces Theorem 2.1. The theorem \lt{written\_theorem} gives the upper bound of Theorem~\ref{th:main} for $\gamma$ and for $\ghat$ separately. That $\gamma\le\ghat$ is clear from the definitions. The words on p.~294 of \cite{BP} could also be read as asking only for $k$ closed trails that differ from each other, not in their last calls. Corollary~\ref{co:all} holds for $\ghat$ in that reading too \inlean{general\_below\_weak\_reading}.

\begin{center}\small
\begin{tabular}{@{}p{0.54\textwidth}l@{}}
\toprule
Result & Lean theorem\\
\midrule
Trails with different last calls are the same as receipts & \lt{hasTrails\_iff}\\
Example \ref{ex:11}, with and without repeated vertices & \lt{eleven\_ok}, \lt{eleven\_below}\\
Example \ref{ex:14}, for $k=1$ and for every $k\ge1$ & \lt{fourteen\_ok}, \lt{fourteen\_all},\\
 & \lt{fourteen\_below}\\
The conjecture is false, and so is each half & \lt{not\_conjecture}, \lt{not\_conjectureGamma},\\
 & \lt{not\_conjectureGammaHat}\\
Theorem \ref{th:main} & \lt{written\_theorem}\\
Corollary \ref{co:all} & \lt{general\_below}\\
Corollary \ref{co:gap} & \lt{saving\_log}, \lt{saving\_unbounded}\\
Lower bounds in \eqref{eq:g} and \eqref{eq:gh} & \lt{theorem\_3\_2\_gamma}, \lt{theorem\_3\_2\_gammaHat}\\
$\ghat(14,k)=7k+23$ for every $k\ge1$ & \lt{gammaHat\_fourteen}\\
$\gamma(7,1)=13$, where the conjecture gives 14 & \lt{gamma\_seven\_one}\\
$\ghat(9,k)=\ceil{9(k+4)/2}-5$ for every odd $k$ & \lt{gammaHat\_nine}\\
\bottomrule
\end{tabular}
\end{center}

The lists for 7 and 9 people are \lt{seven} and \lt{nine} in \texttt{Gossip/Main.lean}.

\emph{Not in Lean:} the upper bounds in \eqref{eq:g} and \eqref{eq:gh} for all $n\ge4$, and the remark on the order of growth after Corollary~\ref{co:gap}, which combines results that are.

\medskip\noindent\textbf{How to rerun it.} With Lean 4.37.1 installed through \texttt{elan}, run in \texttt{anc/lean}:
\begin{verbatim}
lake build
lake env lean Axioms.lean
lake env lean AllAxioms.lean
lake env leanchecker --fresh Gossip.General
lake env leanchecker --fresh Gossip.Eleven
\end{verbatim}
The build takes under a minute. The second command lists the axioms behind 32 selected theorems, among them every result in the table except \lt{fourteen\_ok}. The third does this for all 164 named theorems of the project, so also for the lemmas quoted in brackets in Sections 2 to 4. The last two check the finished proofs again from nothing and print nothing when all is well. \texttt{anc/code/verify\_main\_lists.py} checks the call lists and needs only Python~3. It first compares its lists for 7, 9, 11 and 14 people with the ones in the Lean files. For 7 and for 11 people it has a second list as well, which is not in Lean. It also has a list for 6 people with 11 calls, which only ties with the conjectured value and is not a counterexample. \texttt{anc/code/hou-shigeno-2009-check.py} supports the remark on \cite{HS} in Section~\ref{se:known}. Two exhaustive searches are mentioned in this note, for 11 people with 22 calls and for 10 people with 20. They are C++ programs that are not attached, and nothing here rests on them. \texttt{anc/sha256.json} has the fingerprints of all files in \texttt{anc}.

\section{Is this known?}\label{se:known}

No earlier result found, checked January 3, 2027. We looked in the papers below. On that day we also searched the web, GitHub (code, repositories, issues and pull requests), several public AI mathematics projects, Hexagon and MathDB for the conjecture and its terms. Such searches miss things: GitHub's code search, for one, does not cover every public project. We read Hou and Shigeno \cite{HS} in full, and its 2006 preprint \cite{HSp}. We read Hasunuma and Nagamochi \cite{HN} as a technical report, and Mnatsakanyan et al.~\cite{MK}, which treats only even $n$. Neither of these two gives a scheme with fewer calls than the conjectured value, and the report does not mention the conjecture. Berman and Paul note that their conjecture would settle, for $k=1$, an older one of Berman and Hawrylycz \cite{BH} on gossip that survives any $k$ lost calls. Haddad, Roy and Sch\"affer \cite{HRS} disproved that older conjecture for all but small $k$. The results here do not decide it for $k=1$.

\emph{Lost calls.} A scheme that survives any $k$ lost calls is $k$-verifiable, so upper bounds for that problem are upper bounds for $\gamma$. Hovnanyan et al.~\cite{HNPP} collect several of them and add new ones. None of the explicit upper bounds for the number of calls there is below $f(n,k)$ for $4\le n\le1024$ and $1\le k\le64$, by our comparison, and some are equal to it. One of them, (4.22), is $2n-3+\floor{n/2}$ for $k=1$, stated there without a construction. It equals $f(n,1)$ for every odd $n$, so it gives 24 for 11 people. Example~\ref{ex:11} has 23.

West's problem column of spring 1991 \cite{W} reports on the case of one lost call (two paths in his count). The best construction there has $2.5\,(n-1)$ calls for odd $n$, one more than $f(n,1)$. The best lower bound there is $2.5\,n-\log_2n$, credited to a thesis by A.~K\'ezdy that we have not seen. Read literally for $n=11$, this is just above $24$, more than the $23$ calls of Example~\ref{ex:11}, which can be checked directly. So the printed form can't be meant for $n=11$ as it stands. It may leave out a constant or a condition on $n$. The proved bound \eqref{eq:g} has a similar form: for $k=1$ it is $2.5\,(n-1)-\floor{\log_2n}$, rounded up, which gives $22$ for $n=11$.

\emph{One line in an earlier paper.} Hou and Shigeno do not mention the conjecture. But they write (p.~37) that $\frac n2(k+3)$ calls are enough to survive any $k$ lost calls for $n=6$, $8$ and $10$. For $n=10$ that is $5k+15$, one below the conjectured value $5k+16$, so if it were true it would already refute the conjecture. They give no scheme for $n=10$, and we think the line is a slip. For $k=0$ it gives 15 calls, while 10 people need $2n-4=16$ \cite{BS,HMS}, as the same paper says. Their schemes use $k+3$ rounds in which everyone makes one call, and such a scheme cannot exist for $n=10$: a person may miss a given fact in at most two of the rounds, so all 9 others must hear it at least once in the first three rounds, but those rounds have room for at most $1+2+4=7$ such hearings. Their preprint uses $k+4$ rounds for $n=10$, which gives $5k+20$. We have not shown that $5k+15$ calls are too few for $k\ge1$ when other kinds of scheme are allowed. (For $k=1$ our own search found no scheme with 20 calls or fewer. It is not attached.)

\section{Method and use of AI}\label{se:method}

AI systems did the mathematics. Claude (Anthropic), in several separate sessions, found the lists and the general construction, and wrote the proofs, the programs, the Lean files and this text. Other sessions of Claude and an OpenAI model checked drafts of the proofs, and Codex (OpenAI) was used in the search for earlier work. Lean 4.37.1 checked the formal proof.

The author set up and directed this process, and decided on the outside review, on the Lean proof and on what may be claimed. No human expert has reviewed the proofs or compared the Lean definitions with \cite{BP}.

\end{document}